\documentclass[11pt,a4paper,leqno]{article}
\usepackage[margin=25mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,tabularx,booktabs,xcolor,etoolbox}
\usepackage{caption}
\usepackage[colorlinks=true]{hyperref}
\definecolor{forest}{HTML}{18563D}
\hypersetup{linkcolor=blue,citecolor=forest,urlcolor=blue,
  pdftitle={On Temperley-Lieb subfactors having rational index},
  pdfauthor={Cédric Arhancet}}
\makeatletter
\patchcmd{\l@section}{1.0em}{.48em}{}{\PackageWarning{contents}{Section spacing patch failed}}
\makeatother
\newcommand{\II}{\mathrm{II}}
\newcommand{\Cbb}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\norm}[1]{\left\Vert#1\right\Vert}
\newcommand{\ov}{\overset}
\newcommand{\A}{\mathcal A(R)}
\newcommand{\Irr}{\mathcal I(R)}
\newcommand{\TL}{\mathrm{TLJ}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\numberwithin{equation}{section}
\title{On Temperley-Lieb subfactors having rational index}
\author{C\'edric Arhancet}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\renewcommand{\footnoterule}{}
\insert\footins{\footnotesize\noindent
  \textit{2020 Mathematics Subject Classification.} 46L37.\par
  \noindent\textit{Key words.} Subfactor index, commuting square, biunitary connection, quaternions, Clifford algebras.\par}
\begin{abstract}
For every even $N\geq 6$ we construct an $A_\infty$ subfactor of the hyperfinite $\mathrm{II}_1$ factor with Jones index $\frac{(N-1)^2}{N-2}$. We realize Stojanovic's $N$-star with one infinite arm by a symmetric commuting square. A regular simplex and a finite-dimensional representation of the Clifford relations give the required unitary block matrix. For $N=8$ and $N=10$ explicit quaternionic matrices give horizontal multiplicity two, realizing the indices $\frac{49}{6}$ and $\frac{81}{8}$. We also survey the known index values for hyperfinite $A_\infty$ subfactors.
\end{abstract}
\tableofcontents

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Let $R$ be the separable hyperfinite factor of type $\II_1$. A finite-index subfactor $P\subset R$ is irreducible if $P'\cap R=\Cbb1$. Jones attributes to Connes the problem of determining the possible values of $[R:P]$ under this condition \cite[Problem~1, p.~3]{Jones83}. The first rational noninteger example had index $\frac{9}{2}$ \cite[pp.~31--32]{Bisch94}. Bisch obtained it from a commuting square of countable products of matrix algebras whose vertical graph is a star with three leaves and one infinite arm.

More generally, attach $N-1$ leaves and one infinite arm to a central vertex. We call this graph the $N$-star. In the commuting squares below each horizontal inclusion matrix is $b$ times a vertical one, and $b$ is called the horizontal multiplicity. Stojanovic constructed irreducible subfactors from this graph for $N=5,6,7,9$ and found numerical evidence for a square of horizontal multiplicity two at $N=8$ \cite[Theorem~2.12 and p.~58]{Stojanovic21}. The graph determines the index once the square exists. Constructing the square requires a unitary matrix which remains unitary after rotation and multiplication by trace weights.

For a subfactor with principal graph $A_\infty$, the standard invariant is the Temperley--Lieb--Jones invariant at modulus $\sqrt{[R:P]}$. The smallest known hyperfinite $A_\infty$ index above four is $\|E_{10}\|^2\approx4.02642$. Every irreducible hyperfinite index in $(4,5]$ admits an $A_\infty$ realization \cite{AfzalyMorrisonPenneys23,BischCaceres25,Haagerup94,Schou90}.

\begin{mainthm}\label{thm:index}
The eight-star and the ten-star each admit a symmetric commuting square of horizontal multiplicity two. The resulting subfactors of $R$ have principal and dual principal graphs $A_\infty$ and indices $49/6$ and $81/8$, respectively.
\end{mainthm}

The eight-star construction uses an equilateral triangle of pure quaternions. For the ten-star its place is taken by a regular tetrahedron. A regular simplex and a representation of the Clifford relations give the general result.

\begin{mainthm}\label{thm:mainfamily}
For every even $N \geq 6$ the $N$-star with one infinite arm gives an $A_\infty$ subfactor $P\subset R$ with Jones index
\[
 [R:P]
=\frac{(N-1)^2}{N-2}
=N+\frac{1}{N-2},
\]
and horizontal multiplicity $2^{\frac{N-2}{2}}$ suffices.
\end{mainthm}

In Sections~\ref{sec:core} and~\ref{sec:cells} we construct the eight-star connection and compute its index. The central block is built from seven unit quaternions $q_t$, indexed by $\mathbb F_7$. The symmetry $q_t=q_{-t}$ makes each periodic autocorrelation real, and the Gram matrix is invariant under multiplication by $\mathbb F_7^\times$. Section~\ref{sec:even} extends the autocorrelation calculation to cyclic groups of odd order.

\medskip\noindent\textit{Acknowledgements.} We would like to thank Claude and GPT for their heavy contribution to this work  and Teo Banica for some discussions.

\section{Indices of \texorpdfstring{$A_\infty$}{A-infinity} subfactors of \texorpdfstring{$R$}{R}}
\label{sec:chronology}
Write $\A$ for the indices of finite-index subfactors of $R$ with principal graph $A_\infty$, and $\Irr$ for the indices of its irreducible finite-index subfactors. Jones's unrestricted index set is
\[
 \{4\cos^2(\tfrac{\pi}{n}) : n\ge3\}\cup[4,\infty).
\]
Since $\|A_\infty\|=2$, every $x\in\A$ satisfies $x\ge4$. Jones's index-four example attains this bound \cite{Jones83,JonesMorrisonSnyder14}. It is open whether $\Irr$ contains an interval or a transcendental number, and the same questions are open for $\A$ \cite{BischCaceres25,Popa23}.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{Subfactor index constructions, 1983--1995.}\label{tab:early}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}p{19mm}@{\hspace{4mm}}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Date} & \textbf{Result}\\
\midrule
1983 & Jones determines the unrestricted index range and realizes it in $R$. His index-four subfactor has principal graph $A_\infty$ \cite{Jones83,JonesMorrisonSnyder14}.\\
1988 & Wenzl obtains finite-depth examples from Hecke algebras. One of their indices, $5.048917\ldots$, remains a candidate for a second, $A_\infty$ realization in $R$ \cite{AfzalyMorrisonPenneys23,BischCaceres25,Wenzl88}.\\
1989--90 & Ocneanu, Haagerup and Schou construct examples from graphs, including $E_{10}$ and infinite series of stars. The index is the squared norm of the graph used to construct the square \cite{HaagerupSchou89,PopaICM90,Schou90}.\\
1991--93 & Pimsner--Popa prove graph-norm restrictions under an approximation hypothesis. Popa realizes every index $>4$ with $A_\infty$ in nonhyperfinite factors \cite{PimsnerPopa91,Popa93}.\\
1993--94 & Haagerup identifies $A_\infty$ for the $E_{10}$ and three-star examples and throughout the open range from $4$ to $\frac{5+\sqrt{13}}{2}$ whenever an irreducible inclusion exists \cite{Haagerup94}.\\
1994--95 & Bisch constructs the first rational noninteger index of an irreducible subfactor of $R$, namely $\frac{9}{2}$. This inclusion has graph $A_\infty$. Popa proves a rigidity theorem for infinite tails of principal graphs \cite{Bisch94,NicoaraPopa26,Popa95,Stojanovic21}.\\
\bottomrule
\end{tabularx}
\end{minipage}
\end{center}

Ocneanu's example at $\|E_{10}\|^2$ has vertical graph $E_{10}$ and principal graph $A_\infty$ \cite{Haagerup94,Schou90}. There is a gap in the squared graph norms immediately above four. Popa announced the corresponding gap for all irreducible hyperfinite indices in his Kyoto lecture. The general graph-norm restriction remains open \cite{PimsnerPopa91,Popa93,PopaICM90,Popa23}.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{Subfactor index constructions, 2003--2026.}\label{tab:late}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}p{19mm}@{\hspace{4mm}}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Date} & \textbf{Result}\\
\midrule
2003 & Popa--Shlyakhtenko realize every Temperley--Lieb--Jones invariant of index $x\ge4$ in $L(\mathbb F_\infty)$ \cite{PopaShlyakhtenko03}.\\
2014--15 & The classification, surveyed through $5$ by Jones--Morrison--Snyder and extended to $21/4$ by Afzaly--Morrison--Penneys, identifies the possible alternatives to $A_\infty$ \cite{AfzalyMorrisonPenneys23,JonesMorrisonSnyder14}.\\
2021 & Stojanovic constructs the star inclusions of indices $16/3,25/4,36/5,64/7$. He asks for their standard invariants and records numerical evidence at $49/6$ \cite{Stojanovic21}.\\
2024--25 & Bisch and Cáceres construct examples with $A_\infty$ at all six finite-depth indices in $(4,5]$, including $5$. They also realize $3+\sqrt5$ \cite{BischCaceres24,BischCaceres25,Caceres24}.\\
Nov.\ 2026 & Bisch--Nicoară prove $A_\infty$ for integer-index Hadamard families, including Tao's $6$ and Petrescu's $7$. They identify the standard invariants of Stojanovic's four subfactors \cite{BischNicoaraPetrescu26,BischNicoaraReal26}.\\
Nov.\ 2026 & The circulant $C_8$, $H_9$ and the three-entry Björck matrices at primes $p\equiv1\pmod4$, $p\ge13$, give further $A_\infty$ indices \cite{BanicaOpus26}.\\
Dec.\ 2026 & Nicoară--Popa give a general criterion on the vertical graph of a commuting square, covering the rational stars. Nicoară constructs $A_\infty$ upper intermediate inclusions of index $2m$ from suitable Hadamards of order $m\ge7$ \cite{Nicoara26,NicoaraPopa26}.\\
\bottomrule
\end{tabularx}
\end{minipage}
\end{center}

Write $T(a,b,c)$ and $S(a,b,c,d)$ for stars with the indicated arm lengths, and $\mathrm r(f)$ for the largest real zero of $f$. Tables~\ref{tab:small} and~\ref{tab:medium} give squared norms of stars constructed by Haagerup and Schou together with the $A_\infty$ realizations of the exceptional finite-depth indices. The first column gives the index to five decimal places \cite{BischCaceres24,BischCaceres25,Caceres24,Haagerup94,HaagerupSchou89,Schou90}.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{Examples with $4\le x\le9/2$.}\label{tab:small}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}r@{\hspace{2mm}}l@{\hspace{2mm}}>{\raggedright\arraybackslash}p{36mm}@{\hspace{2mm}}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Index} & \textbf{Exact value} & \textbf{Example} & \textbf{Source}\\
\midrule
4.00000 & $4$ & Jones inclusion & Jones (1983)\\
4.02642 & $\mathrm{r}(t^5-9t^4+27t^3-31t^2+12t-1)$ & $E_{10}$ & Ocneanu (Schou, 1990)\\
4.07960 & $\mathrm{r}(t^3-5t^2+4t-1)$ & $T(1,2,\infty)$ & Schou (1990)\\
4.11491 & $\mathrm{r}(t^3-6t^2+8t-1)$ & $T(2,2,3)$ & Haagerup--Schou (1990)\\
4.14790 & $\mathrm{r}(t^3-7t^2+14t-9)$ & $T(1,3,\infty)$ & Schou (1990)\\
4.17009 & $\mathrm{r}(t^3-7t^2+13t-5)$ & $T(2,2,4)$ & Haagerup--Schou (1990)\\
4.18598 & $\mathrm{r}(t^5-9t^4+27t^3-31t^2+10t-1)$ & $T(1,4,\infty)$ & Schou (1990)\\
4.19869 & $\mathrm{r}(t^3-7t^2+12t-1)$ & $T(2,2,5)$ & Haagerup--Schou (1990)\\
4.21432 & $\mathrm{r}(t^3-6t^2+8t-2)$ & $T(2,2,6)$ & Haagerup--Schou (1990)\\
4.30278 & $(5+\sqrt{13})/2$ & Haagerup & Bisch--Cáceres (2024)\\
4.34292 & $\mathrm{r}(t^3-7t^2+12t-2)$ & $T(3,3,4)$ & Haagerup--Schou (1990)\\
4.36234 & $\mathrm{r}(t^4-9t^3+26t^2-27t+8)$ & $T(3,3,5)$ & Haagerup--Schou (1990)\\
4.37213 & $\mathrm{r}(t^5-10t^4+34t^3-46t^2+22t-2)$ & $T(3,3,6)$ & Haagerup--Schou (1990)\\
4.37720 & $\mathrm{r}(t^3-8t^2+17t-5)$ & Extended Haagerup & Bisch--Cáceres (2024)\\
4.41421 & $3+\sqrt{2}$ & $S(1,1,1,3)$ & Haagerup--Schou (1990)\\
4.46050 & $\mathrm{r}(t^3-7t^2+12t-3)$ & $S(1,1,1,4)$ & Haagerup--Schou (1990)\\
4.48119 & $\mathrm{r}(t^3-8t^2+18t-10)$ & $S(1,1,1,5)$ & Haagerup--Schou (1990)\\
4.49086 & $\mathrm{r}(t^3-6t^2+7t-1)$ & $S(1,1,1,6)$ & Haagerup--Schou (1990)\\
4.50000 & $9/2$ & Four-star with tail & Bisch (1994)\\
\bottomrule
\end{tabularx}
\end{minipage}
\end{center}

The three-stars $T(2,2,n)$ for $n\ge3$ and $T(3,3,n)$ for $n\ge4$, $n\not\equiv3\pmod4$, give infinite families in $\A$. Schou also constructs $T(1,n,\infty)$ for $n=2,3,4$ \cite{Haagerup94,Schou90}. His four-star construction applies to the following arm lengths, with $j\ge1$:
\[
\begin{array}{ll}
 (j,j,k,l),\quad j\le k\le l, & (j,j+1,j+1,j+m),\quad m\ge1,\\
 (j,j+2,j+2,j+2), & (j,j+1,j+2,j+m),\quad 2\le m\le4 .
\end{array}
\]
In particular, $\|S(1,1,1,k)\|^2$ increases to $9/2$ as $k\to\infty$ \cite{Bisch94,Schou90}.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{Examples with $9/2<x\le21/4$.}\label{tab:medium}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}r@{\hspace{2mm}}l@{\hspace{2mm}}>{\raggedright\arraybackslash}p{36mm}@{\hspace{2mm}}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Index} & \textbf{Exact value} & \textbf{Example} & \textbf{Source}\\
\midrule
4.56155 & $(5+\sqrt{17})/2$ & Asaeda--Haagerup & Bisch--Cáceres (2024)\\
4.65109 & $\mathrm{r}(t^3-7t^2+12t-5)$ & $S(1,1,2,3)$ & Haagerup--Schou (1990)\\
4.73205 & $3+\sqrt{3}$ & $3311$ index & Bisch--Cáceres (2024)\\
4.79129 & $(5+\sqrt{21})/2$ & $2221$ index & Bisch--Cáceres (2024)\\
4.86620 & $\mathrm{r}(t^3-7t^2+11t-3)$ & $S(1,2,2,3)$ & Haagerup--Schou (1990)\\
4.93543 & $\mathrm{r}(t^3-7t^2+11t-4)$ & $S(1,2,3,3)$ & Haagerup--Schou (1990)\\
5.00000 & $5$ & $S(2,2,2,2)$ & Bisch--Cáceres (2024)\\
5.06443 & $\mathrm{r}(t^3-7t^2+10t-1)$ & $S(2,2,2,3)$ & Haagerup--Schou (1990)\\
5.08613 & $\mathrm{r}(t^3-8t^2+16t-6)$ & $S(2,2,2,4)$ & Haagerup--Schou (1990)\\
5.12489 & $\mathrm{r}(t^3-7t^2+10t-2)$ & $S(2,2,3,3)$ & Haagerup--Schou (1990)\\
5.16425 & $\mathrm{r}(t^3-8t^2+16t-7)$ & $S(2,2,4,4)$ & Haagerup--Schou (1990)\\
5.23607 & $3+\sqrt{5}$ & $S(3,3,3,3)$ & Bisch--Cáceres (2025)\\
\bottomrule
\end{tabularx}
\end{minipage}
\end{center}

The small-index classification and the constructions of Bisch and Cáceres give
\[
 \A\cap(4,5]=\Irr\cap(4,5].
\]
More generally, for $4<x\le21/4$ and $x\ne x_*$ one has $x\in\A$ if and only if $x\in\Irr$, where
\[
 x_*=\left(\frac{\sin(3\pi/7)}{\sin(\pi/7)}\right)^2\approx5.04892.
\]
These conclusions apply in particular to the four-star indices in this range \cite{AfzalyMorrisonPenneys23,BischCaceres24,BischCaceres25,JonesMorrisonSnyder14}. At $x_*$ Wenzl's construction gives finite depth. Whether $x_*\in\A$ is open \cite{BischCaceres25,Wenzl88}.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{Finite-depth indices in $(4,21/4]$ and their $A_\infty$ realizations in $R$.}\label{tab:exception}
\begin{center}\small
\renewcommand{\arraystretch}{1.1}
\begin{tabularx}{\linewidth}{@{}p{45mm}p{46mm}X@{}}
\toprule
\textbf{Index} & \textbf{Finite-depth example} & \textbf{$A_\infty$ in $R$}\\
\midrule
$(5+\sqrt{13})/2$ & Haagerup & Yes\\
$\approx4.37720$ & Extended Haagerup & Yes\\
$(5+\sqrt{17})/2$ & Asaeda--Haagerup & Yes\\
$3+\sqrt3$ & $3311$ & Yes\\
$(5+\sqrt{21})/2$ & $2221$ & Yes\\
$5$ & Several & Yes\\
$\approx5.04892$ & $\mathfrak{su}(2)_5,\ \mathfrak{su}(3)_4$ & Open\\
$3+\sqrt5$ & Several, including $2D2$ & Yes\\
\bottomrule
\end{tabularx}\end{center}
\end{minipage}
\end{center}

The extended Haagerup index and $x_*$ are the largest roots of $x^3-8x^2+17x-5$ and $x^3-6x^2+5x-1$, respectively. At $3+\sqrt5$ the Fuss--Catalan invariant also has infinite depth. Bisch and Cáceres exclude it for their example by ruling out an intermediate subfactor. They conjecture that every finite-depth hyperfinite index above four belongs to $\A$ and ask whether $\A\cap(4,\infty)=\Irr\cap(4,\infty)$ \cite{BischCaceres25}.

\section{Star and Hadamard constructions}
\label{sec:examples}
For the star with $N-1$ leaves and one infinite arm, the squared norm is
\[
 x_N=\frac{(N-1)^2}{N-2}=N+\frac{1}{N-2},\quad N\geq 4.
\]
Bisch realized $x_4=9/2$, and Stojanovic realized $x_N$ for $N=5,6,7,9$ \cite{Bisch94,Stojanovic21}. Haagerup identified the principal graph in Bisch's example, as recorded by Stojanovic. Bisch and Nicoară proved that Stojanovic's four examples also have principal graph $A_\infty$ \cite{BischNicoaraPetrescu26,Stojanovic21}. In each case the infinite arm contains arbitrarily large path neighborhoods centered at vertices of each parity, so the path criterion of Nicoară and Popa applies \cite[Theorem~6.3 and Corollary~6.4, pp.~20--21]{NicoaraPopa26}.

A complex Hadamard matrix of order $d$ gives a commuting-square subfactor of index $d$. For a prime power $q\geq5$, $q\equiv1\pmod4$, the Paley conference and type~II constructions give $A_\infty$ examples at $q+1$ and $2(q+1)$. Two-entry Hadamard designs with nonreal entry ratio give indices $4h-1$. A Hadamard of order $m\geq7$ with Temperley--Lieb invariant also gives an upper intermediate inclusion of index $2m$ with the same principal graph \cite{BischNicoaraPetrescu26,BischNicoaraReal26,Nicoara26}.

Table~\ref{tab:large} gives one $A_\infty$ realization of every integer from $6$ to $24$ and the star indices $x_N\leq 24$ for $N=5,7,9$ or even $N\geq6$. Together with the examples of Jones and Bisch--Cáceres, this gives $\{4,5,\ldots,24\}\subset\A$.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{Star and Hadamard indices in $21/4<x\le24$.}\label{tab:large}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}r@{\hspace{2mm}}l@{\hspace{2mm}}>{\raggedright\arraybackslash}p{36mm}@{\hspace{2mm}}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Index} & \textbf{Exact value} & \textbf{Example} & \textbf{Source of realization}\\
\midrule
5.33333 & $16/3$ & $5$-star with tail & Stojanovic (2021), \cite{BischNicoaraPetrescu26}\\
6.00000 & $6$ & Tao matrix & Bisch--Nicoară (2026)\\
6.25000 & $25/4$ & $6$-star with tail & Stojanovic (2021), \cite{BischNicoaraPetrescu26}\\
7.00000 & $7$ & Petrescu $P_7$ & Bisch--Nicoară (2026)\\
7.20000 & $36/5$ & $7$-star with tail & Stojanovic (2021), \cite{BischNicoaraPetrescu26}\\
8.00000 & $8$ & Circulant $C_8$ & \cite{BanicaOpus26}\\
8.16667 & $49/6$ & $8$-star with tail & Theorem~\ref{thm:index}\\
9.00000 & $9$ & $H_9$ & \cite{BanicaOpus26}\\
9.14286 & $64/7$ & $9$-star with tail & Stojanovic (2021), \cite{BischNicoaraPetrescu26}\\
10.00000 & $10$ & Fourth-root Hadamard & Bisch--Nicoară (2026)\\
10.12500 & $81/8$ & $10$-star with tail & Proposition~\ref{prop:ten}\\
11.00000 & $11$ & Two-entry design & Bisch--Nicoară (2026)\\
12.00000 & $12$ & Real Paley type II & Bisch--Nicoară (2026)\\
12.10000 & $121/10$ & $12$-star with tail & Theorem~\ref{thm:even}\\
13.00000 & $13$ & Björck, three-entry & \cite{BanicaOpus26}\\
14.00000 & $14$ & Fourth-root Hadamard & Bisch--Nicoară (2026)\\
14.08333 & $169/12$ & $14$-star with tail & Theorem~\ref{thm:even}\\
15.00000 & $15$ & Sylvester-core design & Bisch--Nicoară (2026)\\
16.00000 & $16$ & Double of $C_8$ & Nicoară (2026), \cite{BanicaOpus26}\\
16.07143 & $225/14$ & $16$-star with tail & Theorem~\ref{thm:even}\\
17.00000 & $17$ & Björck, three-entry & \cite{BanicaOpus26}\\
18.00000 & $18$ & Paley conference & Bisch--Nicoară (2026)\\
18.06250 & $289/16$ & $18$-star with tail & Theorem~\ref{thm:even}\\
19.00000 & $19$ & Björck, two-entry & Bisch--Nicoară (2026)\\
20.00000 & $20$ & Real Paley type II & Bisch--Nicoară (2026)\\
20.05556 & $361/18$ & $20$-star with tail & Theorem~\ref{thm:even}\\
21.00000 & $21$ & Cube-root Hadamard & Bisch--Nicoară (2026)\\
22.00000 & $22$ & Double of order $11$ & Nicoară (2026)\\
22.05000 & $441/20$ & $22$-star with tail & Theorem~\ref{thm:even}\\
23.00000 & $23$ & Björck, two-entry & Bisch--Nicoară (2026)\\
24.00000 & $24$ & Double of order $12$ & Nicoară (2026)\\
\bottomrule
\end{tabularx}
\end{minipage}
\end{center}

For the Björck matrices of simple index two, the two-entry case at primes $p\equiv3\pmod4$, $p\ge7$, follows from the design theorem of Bisch and Nicoară \cite{BischNicoaraPetrescu26}. The three-entry case at primes $p\equiv1\pmod4$, $p\ge13$, is proved in \cite{BanicaOpus26}, as are the cases $C_8$ and $H_9$. The two Björck families thus realize every prime index $p\ge7$. Taking both inputs equal to $C_8$ in Nicoară's construction gives the upper intermediate inclusion of index $16$ \cite{BanicaOpus26,Nicoara26}.

Other Hadamard realizations include the generic three-parameter Karlsson family at $6$, the circulants $C_{7C},C_{7D}$ at $7$, $C_{10}$ at $10$, $N_{11},N'_{11}$ at $11$, $C_{14},C_{15}$ at $14,15$, and Björck matrices of simple index three at $13,19$ \cite{BanicaOpus26}.

For a Paley conference matrix $C$, the fourth-root Hadamard $C+iI$ has order $q+1$. The type~II Hadamard of order $2(q+1)$ is real, and doubling it gives $4(q+1)\in\A$. Montgomery established infinite depth for the type~II and Petrescu families \cite{Montgomery21}. The Temperley--Lieb results of Bisch and Nicoară also cover real Hadamards of order $d>4$ with $d\equiv4\pmod8$, Hadamards over $\mathbb Q(i)$ of order $d>2$ with $d\equiv2\pmod4$, and cube-root Hadamards with $d>3$, $3\mid d$ and $9\nmid d$ \cite{BischNicoaraPetrescu26,BischNicoaraReal26}. Whether every integer $d>4$ belongs to $\A$ is open.

\section{A quaternionic solution of the central block equations}
\label{sec:core}
Write $\mathbf i,\mathbf j,\mathbf k$ for the standard imaginary quaternion units. We identify the pure quaternions with $\R^3$ in this ordered basis. For complex $z,w$, regard $z+w\mathbf j$ as a quaternion, with the complex imaginary unit corresponding to $\mathbf i$. The faithful complex matrix representation
\[
\rho(z+w\mathbf j) =
\begin{bmatrix}z&w\\-\overline w&\overline z\end{bmatrix}
\]
sends quaternionic conjugation to the adjoint. In particular, $\rho(q)$ is unitary whenever $q$ is a unit quaternion.

Let $q_0 = -\mathbf k$. For $t = 1,2,3$ set $\theta_t = 2\pi(t-1)/3$ and define
\begin{equation}
\label{eq:sequence}
q_{-t} = q_t =
\frac{\sqrt{35}}6\big(\cos(\theta_t)\mathbf i + \sin(\theta_t)\mathbf j\big)
+\frac16\mathbf k .
\end{equation}
The indices here and below belong to $\mathbb F_7$. Each term has norm one. The horizontal components of $q_1,q_2,q_3$ sum to zero and their vertical components sum to $\mathbf k/2$. Consequently $q_0+2(q_1+q_2+q_3) = 0$.

\begin{lemma}
\label{lem:correlations}
For any $h \in \mathbb F_7$ let $S_h = \sum_{t \in \mathbb F_7}q_{t+h}\overline{q_t}$. Then $S_0 = 7$ and $S_h = -\tfrac76$ for any $h \ne 0$.
\end{lemma}

\begin{proof}
The involution $t \mapsto -t-h$ replaces each summand in $S_h$ by its quaternionic conjugate. Hence $S_h$ is real. For pure quaternions $x,y$ the identity $\Re(x\overline y) = \la x,y\ra$ gives $S_h = \sum_t \la q_{t+h},q_t\ra$. The inner product of two distinct members of $q_1,q_2,q_3$ is
\[
\frac{35}{36}\cos(2\pi/3)+\frac{1}{36} = -\frac{11}{24}.
\]
Moreover, $\la q_0,q_t\ra = -\tfrac16$ whenever $t \ne 0$. Multiplication by any $a \in \mathbb F_7^\times$ fixes zero and permutes the three nonzero pairs $\{t,-t\}$. By these inner products it preserves the Gram matrix of the indexed vectors. Changing variables in the real sum gives $S_{ah} = S_h$. Thus all nonzero shifts have the same autocorrelation. We have $S_0 = 7$ and
\[
\sum_{h \in \mathbb F_7} S_h
= \Big(\sum_{t \in \mathbb F_7}q_t\Big)
  \overline{\Big(\sum_{t \in \mathbb F_7}q_t\Big)}
= 0.
\]
It follows that each of the other six correlations is $-\tfrac76$.
\end{proof}

Let $I_m$ denote the identity matrix of order $m$. Define a $7$ by $7$ array $X$ of $2$ by $2$ blocks by $X_{ij} = \rho(q_{j-i})$ for $i,j \in \mathbb F_7$, and let $B$ be the column consisting of seven copies of $I_2$. Put
\begin{equation}
\label{eq:core}
U =
\begin{bmatrix}
\frac{\sqrt6}{7}X & \frac{1}{\sqrt7}B\\[2pt]
\frac{1}{\sqrt7}B^* & 0
\end{bmatrix}.
\end{equation}

\begin{prop}
\label{prop:core}
The matrix $U$ is unitary. The $49$ interior blocks are $\tfrac{\sqrt6}{7}$ times unitaries, the fourteen nonzero border blocks are $\tfrac1{\sqrt7}$ times $I_2$, and the remaining block vanishes.
\end{prop}

\begin{proof}
The sum of each block row of $X$ is zero. For indices $i,k \in \mathbb F_7$, the $(i,k)$ block of $XX^*$ equals $\rho(S_{k-i})$. Lemma~\ref{lem:correlations} gives
\[
XX^* = \frac{49}{6}I_{14}-\frac76BB^*.
\]
Since $XB = 0$ and $B^*B = 7I_2$, multiplication in \eqref{eq:core} now gives $UU^* = I_{16}$. The square matrix $U$ is therefore unitary. The assertion about its blocks follows from \eqref{eq:sequence} and the definition of $\rho$.
\end{proof}

Can the eight-star be realized at horizontal multiplicity one? By Stojanovic's block criterion \cite[Proposition~2.5, p.~34]{Stojanovic21}, this asks for an $8$ by $8$ unitary with entry moduli $\sqrt6/7$ in the upper left $7$ by $7$ block, $1/\sqrt7$ on the border, and zero in the last corner. Stojanovic's numerical computations suggest a negative answer.

\section{The connection and its horizontal limits}
\label{sec:cells}
Let $\Gamma$ be the tree with central vertex $o$, seven adjacent leaves and a simple infinite arm starting at $o$. Give $o$ even parity. We denote by $G$ the matrix with odd rows and even columns, with entry one for adjacent vertices and zero otherwise. Put $r = \tfrac1{\sqrt6}$, $d = \tfrac7{\sqrt6}$. Give $o$ weight $1$, each leaf weight $\tfrac1d$, and the vertex at distance $m \geq 1$ on the arm weight $r^m$. The resulting vector $h$ is positive and belongs to both $\ell^1$ and $\ell^2$. The adjacency operator $T$ satisfies $Th = dh$. Indeed the sum of neighboring weights at a leaf is $1$, the equation at $o$ follows from $7/d+r = d$, and the equations on the arm follow from $r+r^{-1} = d$. Write $t,s$ for the restrictions of $h$ to the even and odd vertices, respectively. Then
\begin{equation}
\label{eq:weights}
Gt = ds,\quad G^{\mathrm t}s = dt,\quad \norm{G} = d .
\end{equation}
For the norm identity, sum $2|x_vx_w| \leq |x_v|^2h_w/h_v+|x_w|^2h_v/h_w$ over the unoriented edges of $\Gamma$ for a finitely supported vector $x$. This gives $|\la Tx,x\ra| \leq d\norm{x}^2$. Since $T$ is bounded, its degrees being at most eight, and selfadjoint, we obtain $\norm{T} \leq d$. The eigenvector $h$ gives the reverse bound. The bipartite block decomposition of $T$ gives $\norm{G} = \norm{T}$.

With rows indexed by the matrix summands of the smaller algebra, Stojanovic's square \cite[(2.3), p.~24]{Stojanovic21} takes the form
\begin{equation}
\label{eq:square}
\begin{matrix}
 C&\subset_{2G}&D\\
 \cup_{G^{\mathrm t}}&&\cup_{G}\\
 A&\subset_{2G^{\mathrm t}}&B .
\end{matrix}
\end{equation}
Thus our $G$ is the transpose of the bottom-left to top-left matrix denoted by $G$ in \cite[(2), pp.~22--23]{Bisch94}. Start with the bounded product of a copy of $\Cbb$ at every even vertex in $A$. Propagate matrix sizes using the transpose inclusion matrices. The two paths from $A$ to $D$ have the same multiplicities since $(2G^{\mathrm t})G = G^{\mathrm t}(2G)$. The other symmetry identity is $(2G)G^{\mathrm t} = G(2G^{\mathrm t})$. Each summand is finite-dimensional since a ball of finite radius in $\Gamma$ is finite. For the traces of a minimal projection in each matrix summand of $A,B,C,D$ take the respective vectors
\begin{equation}
\label{eq:trace}
(a,b,c,e) = \frac{1}{Z}\big(2d^2t,ds,2ds,t\big),\quad Z = 2d^2\sum_i t_i .
\end{equation}
The identities \eqref{eq:weights} verify compatibility along every inclusion. Each trace is faithful and normal, and the common trace of the unit is one.

\begin{lemma}
\label{lem:cells}
The matrix in Proposition~\ref{prop:core} extends to a biunitary connection on \eqref{eq:square}. The resulting square is a symmetric, trace-preserving commuting square.
\end{lemma}

\begin{proof}
For even $i,k$ let $u^{(i,k)}$ identify the two bases of two-step paths from $i$ to $k$. Each path through an intermediate odd neighbor carries one horizontal multiplicity coordinate in $\{1,2\}$. For $i = k = o$ take $u^{(o,o)} = U$ with the leaves first and the arm last. If $i = k \ne o$, interchange its two neighboring vertices using $I_2$ in both off-diagonal positions and zero on the diagonal. Distinct even endpoints at distance two have one common neighbor, and we take $I_2$. These cases exhaust the nonempty path spaces. The matrix $u^{(o,o)}$ is unitary by Proposition~\ref{prop:core}, and the other matrices $u^{(i,k)}$ are permutation matrices.

Fix odd labels $j,l$. The rows and columns of the rotated matrix $v^{(j,l)}$ are indexed by common even neighbors $i,k$ and multiplicity coordinates $\alpha,\beta$. Equation~(3) of \cite[p.~24]{Bisch94} gives
\begin{equation}
\label{eq:rotation}
 v^{(j,l)}_{(i,\alpha),(k,\beta)}
 = \sqrt{\frac{a_i e_k}{b_j c_l}}
 u^{(i,k)}_{(j,\alpha),(l,\beta)}
 \ov{\eqref{eq:trace}}{=}
 \sqrt{\frac{t_i t_k}{s_j s_l}}
 u^{(i,k)}_{(j,\alpha),(l,\beta)}.
\end{equation}
We check unitarity for each nonempty pair. First suppose that $j \ne l$. There is at most one common even neighbor $i$, and then $k = i$. If $i = o$, the multiplier in \eqref{eq:rotation} is $d$ for two leaves and $\sqrt{d/r} = \sqrt7$ for a leaf and the first arm vertex. These factors cancel the respective block coefficients $\tfrac{\sqrt6}{7}$ and $\tfrac1{\sqrt7}$ of $U$. At any other common even vertex we have $t_i^2 = s_j s_l$ by geometric progression, and its interchange contributes $I_2$.

Now suppose that $j = l$ is a leaf. Then $i = k = o$ and multiplication by $d$ gives a unitary diagonal leaf block. Finally, if $j = l$ lies on the arm, it has two even neighbors. Each diagonal block vanishes by the interchange rule or, at $o$, by the zero corner of $U$. The off-diagonal blocks are $I_2$ because $i \ne k$ and $t_i t_k = s_j^2$. This equality includes the first arm vertex, whose weight is $r$ and whose even neighbors have weights $1,r^2$. Hence the rotated matrix at an arm vertex interchanges its two even neighbors and is unitary.

The direct sums over $(i,k)$ and over $(j,l)$ are both unitary. By Bisch's path criterion \cite[p.~24, (3)]{Bisch94}, the two path realizations give a commuting square for the traces \eqref{eq:trace}. Following \cite[p.~6]{Stojanovic21}, for inclusion matrices $G_1,H,K,L$ along $A\subset B$, $B\subset D$, $A\subset C$, $C\subset D$, symmetry requires $G_1H=KL$ and $G_1^{\mathrm t}K=HL^{\mathrm t}$. Both identities hold for \eqref{eq:square}. All four inclusion graphs are connected and locally finite, since they are $\Gamma$ with edge multiplicities one or two. Thus $(u,v)$ defines a symmetric commuting square by Ocneanu's biunitary criterion in the form \cite[Theorem~1.3, pp.~6--7]{Stojanovic21}. In the statement of \cite[Theorem~1.3]{Stojanovic21} the trace vectors of $C$ and $D$ are interchanged by a misprint. The correct normalization agrees with \cite[(3), p.~24]{Bisch94}, is used in \cite[p.~26]{Stojanovic21} and is \eqref{eq:rotation}. The trace on $D$ is given by the Perron--Frobenius vector $t$ of $L^{\mathrm t}L=4G^{\mathrm t}G$, where $L=2G$. By \cite[Remark~1.11, pp.~10--11]{Stojanovic21}, following Schou \cite{Schou90}, the square therefore iterates by horizontal basic constructions to a sequence of symmetric commuting squares. This is the nondegeneracy required in \cite[p.~22]{Bisch94}.
\end{proof}

\begin{prop}
\label{prop:tower}
Iterate the horizontal basic constructions of the square in Lemma~\ref{lem:cells}, and let $P,M$ be the weak closures of the lower and upper rows in the trace representation. Then $P,M$ are separable hyperfinite $\II_1$ factors, $P'\cap M = \Cbb1$ and $[M:P] = \tfrac{49}{6}$.
\end{prop}

\begin{proof}
The vertical graph is connected and locally finite. Its center and seven leaves form a finite star with one infinite arm attached. The center has degree eight, so the graph is neither $A_\infty$ nor $D_\infty$. Its Perron weights are summable by \eqref{eq:weights} and the geometric decay along the arm. Lemma~\ref{lem:cells} and \eqref{eq:trace} give a symmetric square with a finite trace. Bisch's criterion following diagram~(2) of \cite[p.~23]{Bisch94} therefore gives hyperfinite $\II_1$ factors with
\[
[M:P] = \norm{G}^2 \ov{\eqref{eq:weights}}{=} \frac{49}{6}.
\]
It is the vertical matrix $G$ whose norm occurs here. In the precise form \cite[Remark~1.11 and (1.3), pp.~10--11]{Stojanovic21} the index is $\norm{H}^2 = \norm{K}^2$ for the vertical matrices $H = G$ and $K = G^{\mathrm t}$.

We check that $M$ is approximately finite dimensional in the sense of \cite[Definition~1.4.10, p.~18]{JoS97}. Write $Q_0 = C \subset Q_1 = D \subset Q_2 \subset \cdots$ for the upper row and $\tau$ for its trace. Each $Q_m$ is a countable direct sum of matrix algebras. By local finiteness, the central support in $Q_{m+1}$ of a finite sum of summands of $Q_m$ is a finite sum of summands of $Q_{m+1}$. Since the trace is finite, we may choose inductively central projections $z_m \in Q_m$, each a finite sum of minimal central projections, such that $z_m \leq z_{m+1}$ and $\tau(1-z_m) \leq 2^{-m}$. The algebras $F_m = z_mQ_mz_m \oplus \Cbb(1-z_m)$ are finite-dimensional. We have $F_m \subset F_{m+1}$, since $z_mQ_mz_m \subset z_{m+1}Q_{m+1}z_{m+1}$ and $1-z_m = (z_{m+1}-z_m)+(1-z_{m+1})$ with $z_{m+1}-z_m \in z_{m+1}Q_{m+1}z_{m+1}$. For $x \in Q_k$ and $m \geq k$ the element $z_mxz_m$ belongs to $F_m$, and $\norm{x-z_mxz_m}_2 \leq 2\norm{x}\tau(1-z_m)^{1/2}$. Hence $\bigcup_m F_m$ is dense for $\norm{\cdot}_2$ in $\bigcup_k Q_k$ by bounded sequences, and therefore weakly dense in $M$ in the trace representation. The same argument applies to $P$. Thus $P$ and $M$ are isomorphic to $R$ by the uniqueness theorem of Murray and von Neumann \cite[Theorem~1.4.11, p.~18]{JoS97}.

The relative-commutant estimate recalled by Bisch on the same page of \cite{Bisch94}, due to Schou, bounds $\dim(P'\cap M)$ by the square of the least row sum of $G$ and $G^{\mathrm t}$. A leaf row of $G$ has sum one. The precise statements are \cite[Theorem~1.14, p.~15, and Corollary~1.15, p.~18]{Stojanovic21}, with the vertical matrices $H = G$ and $K = G^{\mathrm t}$. Since $P'\cap M$ contains the scalars, it equals $\Cbb1$.
\end{proof}

We apply \cite[\S6]{NicoaraPopa26} with $A_{0,0}=A$, $A_{1,0}=C$, $A_{0,1}=B$ and $A_{1,1}=D$. Its standing assumptions on p.~19 are satisfied: the corners are countable direct sums of matrix algebras, the square is symmetric and nondegenerate by Lemma~\ref{lem:cells}, the four inclusion graphs are connected and locally finite with bounded adjacency operators, the traces \eqref{eq:trace} are Markov with scalar indices, and $P\subset M$ is irreducible, hence extremal, with index the vertical Markov index $\norm{G}^2$. The graph $\Lambda$ of $A\subset C$ is $\Gamma$, with $A$ on the even side. On the infinite arm there are vertices of each parity whose radius-$n$ balls are paths of length $2n$, for every $n$. Proposition~\ref{prop:tower} gives irreducibility and index $49/6>4$, so the path criterion \cite[Theorem~6.3, p.~20]{NicoaraPopa26} gives principal and dual principal graphs $A_\infty$ and standard invariant $\TL(7/\sqrt6)$. This proves the eight-star assertion of Theorem~\ref{thm:index}.

\section{Simplex and Clifford constructions for even stars}
\label{sec:even}
For a nonzero shift modulo seven, the two terms containing $q_0$ each contribute $-1/6$, the term with $t+h=-t$ contributes $1$, and the other four terms each contribute $-11/24$. Their sum is $-7/6$. The same count works on a cyclic group of any odd order.

Let $N\ge4$ and put $m=N-1$. We write $\mathbb Z_m$ for the cyclic group of order $m$. The vertical graph has $m$ leaves and one infinite arm. The horizontal multiplicity $b$ is the order of the unitary blocks. In the notation of Section~\ref{sec:cells}, the upper and lower horizontal matrices are now $bG$ and $bG^{\mathrm t}$, respectively. Stojanovic's criterion \cite[Proposition~2.5, p.~34]{Stojanovic21} asks for a unitary of order $Nb$ whose upper left $m$ by $m$ array consists of $\sqrt{m-1}/m$ times unitary blocks. Its last column and last row consist of $1/\sqrt m$ times unitary blocks, and its bottom right block is zero.

\begin{lemma}\label{lem:border}
Let $Q_t\in U(b)$ for $t\in\mathbb Z_m$. Suppose that $\sum_t Q_t=0$ and that
\[
  \sum_{t\in\mathbb Z_m} Q_{t+h}Q_t^*=-\frac{m}{m-1}I_b
\]
for every $h\ne0$. Then the $N$-star admits a symmetric commuting square of horizontal multiplicity $b$.
\end{lemma}
\begin{proof}
Set $X_{ij}=Q_{j-i}$ for $i,j\in\mathbb Z_m$ and let $B$ be the column of $m$ copies of $I_b$. The zero-shift correlation is $mI_b$. Evaluating $(XX^*)_{ij}$ at the shift $j-i$ gives
\[
 XX^*=\frac{m^2}{m-1}I_{mb}-\frac{m}{m-1}BB^*,\qquad XB=0,\qquad B^*B=mI_b.
\]
It follows by block multiplication that
\[
 U=\begin{bmatrix}
 \dfrac{\sqrt{m-1}}m X & \dfrac1{\sqrt m}B\\[3pt]
 \dfrac1{\sqrt m}B^* & 0
 \end{bmatrix}
\]
satisfies $UU^*=I_{Nb}$. This is precisely the unitary in \cite[Proposition~2.5, p.~34]{Stojanovic21}, with unitary blocks $Q_{j-i}$ and $I_b$.
\end{proof}

For even $N\ge6$ write $m=N-1=2k+1$, so $k\ge2$. The nonzero elements of $\mathbb Z_m$ come in $k$ pairs $\{a,-a\}$. Take a unit vector $e\in\mathbb R^k$ and vertices $u_1,\ldots,u_k$ of a centered unit regular simplex in $e^\perp$. Thus $\sum_a u_a=0$ and $\langle u_a,u_{a'}\rangle=-1/(k-1)$ for $a\ne a'$. Put $c=1/(2k)$ and set
\[
 x_0=-e,\qquad x_a=x_{-a}=ce+\sqrt{1-c^2}\,u_a,\qquad 1\le a\le k .
\]
These are unit vectors, and their sum over $\mathbb Z_m$ is $(-1+2kc)e=0$.

\begin{lemma}\label{lem:simplex}
Let $C$ be a real-linear map from $\mathbb R^k$ to self-adjoint complex matrices of order $b$ satisfying
\[
 C(x)C(y)+C(y)C(x)=2\langle x,y\rangle I_b.
\]
Then the matrices $Q_t=C(x_t)$ satisfy the hypotheses of Lemma~\ref{lem:border}.
\end{lemma}
\begin{proof}
The relation with $y=x$ gives $C(x)^2=\|x\|^2 I_b$. Thus each $Q_t$ is unitary and $\sum_t Q_t=0$ by linearity. In the correlation at shift $h$, the involution $t\mapsto -t-h$ replaces $Q_{t+h}Q_t$ with $Q_tQ_{t+h}$. Averaging the two expressions gives
\[
 \sum_t Q_{t+h}Q_t^*=\left(\sum_t\langle x_{t+h},x_t\rangle\right)I_b .
\]
Suppose $h\ne0$. The indices $t=0,-h$ contribute $-c$ each. Among the remaining indices, the equality of the two sign pairs is equivalent to $2t=-h$. It has exactly one solution $t=-h/2$ since $m$ is odd. This solution differs from $0$ and $-h$, and its contribution is $1$. Each of the other $m-3$ terms is the inner product of two distinct simplex classes, namely $c^2-(1-c^2)/(k-1)$. Thus the correlation is independent of $h\ne0$, including when $h$ is a nonunit of $\mathbb Z_m$. Summing over all $h$ gives $(\sum_t Q_t)(\sum_t Q_t)^*=0$. The zero-shift term is $mI_b$, hence the common nonzero-shift value is $-mI_b/(m-1)$.
\end{proof}

To construct $C$, give $\bigwedge\mathbb C^k$ the inner product for which the standard exterior basis is orthonormal. If $\varepsilon(x)$ denotes exterior multiplication by $x$, take
\[
 C(x)=\varepsilon(x)+\varepsilon(x)^*,\qquad x\in\mathbb R^k.
\]
Exterior products anticommute, as do their adjoints, and
$\varepsilon(x)^*\varepsilon(y)+\varepsilon(y)\varepsilon(x)^*=\langle x,y\rangle I$ for real $x,y$. Consequently $C$ satisfies Lemma~\ref{lem:simplex} with $b=2^k$.

\begin{thm}\label{thm:even}
For every even $N\ge6$ there is a symmetric commuting square on the $N$-star with one infinite arm, with horizontal multiplicity $2^{(N-2)/2}$. Its horizontal limits give an $A_\infty$ subfactor $P\subset R$ with
\[
 [R:P]=\frac{(N-1)^2}{N-2}=N+\frac{1}{N-2}.
\]
In particular these rational noninteger indices have unbounded reduced denominators.
\end{thm}
\begin{proof}
Lemmas~\ref{lem:border} and \ref{lem:simplex}, applied to the exterior representation, supply the square. For the index, put $r=(m-1)^{-1/2}$ and $d=m/\sqrt{m-1}$. Give the center weight $1$, the leaves weight $1/d$, and the successive arm vertices weights $r,r^2,\ldots$. The weight equations follow from $m/d+r=d$ and $r+r^{-1}=d$. This positive summable vector is in $\ell^2$, and the edge estimate in Section~\ref{sec:cells}, with degrees at most $N$, gives $\|G\|=d$. The countable commuting-square construction gives hyperfinite factors and index $d^2$ \cite[Remark~1.11 and (1.3), pp.~10--11]{Stojanovic21}. The argument in the proof of Proposition~\ref{prop:tower} applies verbatim and shows that both factors are isomorphic to $R$. A leaf has a row sum of one, so the inclusion is irreducible by \cite[Theorem~1.14, p.~15, and Corollary~1.15, p.~18]{Stojanovic21}.

For each radius $n$, take an even and an odd vertex at distance greater than $n$ from the center on the arm. Both radius-$n$ balls are paths of length $2n$. The standing assumptions of \cite[\S6]{NicoaraPopa26} are checked as after Proposition~\ref{prop:tower}. Since $d^2>4$, the criterion \cite[Theorem~6.3, p.~20]{NicoaraPopa26} gives principal and dual principal graphs $A_\infty$, with standard invariant $\TL(d)$. Finally $(N-1)^2$ is congruent to $1$ modulo $N-2$, giving the asserted reduced denominator. This proves Theorem~\ref{thm:mainfamily}.
\end{proof}

For any such square, the normalized trace on its $n$-box spaces satisfies
\[
 (N-1)^n\tau(p)\in\mathbb Z\qquad(p\text{ a projection in }P_{n,+}\text{ or }P_{n,-})
\]
by \cite[Proposition~6.5, p.~21]{NicoaraPopa26}, where $P_{n,\pm}$ are the higher relative commutants. In particular the modulus at $N=8$ is $7/\sqrt6$ and the trace denominators divide $7^n$.

Write $b_N$ for the least horizontal multiplicity of a square on the $N$-star. Stojanovic obtained $b_N=1$ for $N=5,6,7,9$ \cite{Stojanovic21}. For even $N\ge6$, Theorem~\ref{thm:even} gives $b_N\le 2^{(N-2)/2}$. What is $b_N$ for the remaining even $N$, and is it bounded independently of $N$? Numerical computations reported in \cite[p.~58]{Stojanovic21} suggest $b_N=1$ for several consecutive $N\ge10$.

For $N=10$ the four sign pairs in $\mathbb Z_9$ correspond to the vertices of a regular tetrahedron. This gives a second quaternionic realization.

\begin{prop}\label{prop:ten}
The ten-star admits a symmetric commuting square of horizontal multiplicity two. Its subfactor is $A_\infty$ and has index $81/8$.
\end{prop}
\begin{proof}
Identify the pure quaternions with $\mathbb R^3$. Take the four vectors
\[
 u_1=\frac{(1,1,1)}{\sqrt3},\quad u_2=\frac{(1,-1,-1)}{\sqrt3},\quad
 u_3=\frac{(-1,1,-1)}{\sqrt3},\quad u_4=\frac{(-1,-1,1)}{\sqrt3}.
\]
For $1\le a\le4$ put $q_a=q_{-a}=(1+\sqrt{63}\,u_a)/8$ in $\mathbb H$, and put $q_0=-1$. The indices lie in $\mathbb Z_9$. Each quaternion has norm one and $\sum_t q_t=0$. The inner products in $\mathbb R^4$ are $-1/8$ with $q_0$ and $(1-63/3)/64=-5/16$ between distinct nonzero sign classes. As in Lemma~\ref{lem:correlations}, pairing $t$ with $-t-h$ makes the correlation real, so it equals $\sum_t\langle q_{t+h},q_t\rangle$. Counting the terms as in the proof of Lemma~\ref{lem:simplex}, for every $h\ne0$ it is
\[
 2(-1/8)+1+6(-5/16)=-9/8.
\]
Apply Lemma~\ref{lem:border} with $Q_t=\rho(q_t)$, $m=9$, $b=2$. The interior and border coefficients are $\sqrt8/9$ and $1/3$, giving a unitary of order $20$. The index and graph conclusions follow from the weight and tail arguments in the proof of Theorem~\ref{thm:even}. This completes the proof of Theorem~\ref{thm:index}.
\end{proof}

Can the ten-star in Proposition~\ref{prop:ten} also be realized at horizontal multiplicity one?

{\small\normalfont\color{black}
\hypersetup{allcolors=black}

}
\medskip
\noindent\begin{minipage}[t]{.49\linewidth}\small\raggedright
C\'edric Arhancet\\
6 rue Didier Daurat, 81000 Albi, France\\
\href{https://sites.google.com/site/cedricarhancet}{https://sites.google.com/site/cedricarhancet}\\
\href{mailto:cedric.arhancet@protonmail.com}{cedric.arhancet@protonmail.com}\\
ORCID \href{https://orcid.org/0000-0002-5179-6972}{0000-0002-5179-6972}

\end{minipage}\hfill
\end{document}